\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{conjecture}[lemma]{Conjecture}
\newtheorem{question}[lemma]{Question}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\definecolor{cA}{HTML}{0072B2}
\definecolor{cB}{HTML}{E69F00}
\definecolor{cC}{HTML}{009E73}
\definecolor{cD}{HTML}{CC79A7}
\newcommand{\F}{\mathbb{F}_2}

\title[Touching pairs among curves that meet exactly once]{Curves that pairwise meet exactly once\\ can have superlinearly many touching pairs}
\author{Vamshi Jandhyala}
\date{27 December 2026. Preprint v2 (v1: 26 December 2026); not peer reviewed}

\begin{document}

\begin{abstract}
A family of Jordan arcs in the plane is precisely $1$-intersecting if every two arcs have exactly one common point, at which they either cross or touch, and no three arcs pass through a point. Pach conjectured that such a family of $n$ arcs has only $O(n)$ touching pairs. We disprove this. For every $d\ge2$ we construct $2^d$ arcs, all with one endpoint on a common circle and otherwise outside it, that are precisely $1$-intersecting and whose touching graph is the $d$-dimensional hypercube, so that they have $\tfrac12 n\log_2 n$ touching pairs. Every arc touches $\log_2 n$ others. For every $n$ the maximum number of touching pairs is therefore at least $\tfrac14 n\log_2 n$; the best upper bound known is $O(n^{3/2})$. For families of this kind, with all arcs starting on a common closed curve and staying on one side of it, we prove a matching upper bound $O(n\log n)$, so the order of magnitude is settled there. The arcs are described by explicit rules on binary strings. The proof that they exist reduces realisability in the plane to an Euler characteristic count, uses that it suffices to check every four arcs at a time, and settles all four-arc configurations of every dimension at once by a finite closure computation.
\end{abstract}

\maketitle

\section{Introduction}

Draw $n$ curves in the plane so that every two of them meet in exactly one point. At that point the two curves either cross, or they touch: they meet and separate again without passing through each other. How many of the $\binom n2$ pairs can touch? If the curves are straight segments, none can touch except at endpoints. With curved arcs a few touching pairs can always be arranged, but the condition that \emph{every} pair meets exactly once constrains the whole family. Pach conjectured that it forces the number of touching pairs to be linear in $n$.

To be precise, we follow Ackerman and Keszegh \cite{ak26}. A \emph{curve} is a Jordan arc, the image of an injective continuous map $[0,1]\to\mathbb R^2$. A family of curves is \emph{precisely $1$-intersecting} if every two curves have exactly one common point, and no point lies on three curves. Two curves with exactly one common point $p$ \emph{cross} at $p$ if near $p$ each passes from one side of the other to the other side, and \emph{touch} otherwise. For piecewise smooth curves, which are all we construct, this means that a small circle around $p$ meets each curve in two points and the two pairs of points alternate along the circle. The \emph{touching graph} of the family has the curves as vertices and the touching pairs as edges; let $T$ be its number of edges.

\begin{conjecture}[Pach; see \cite{ghk,ak24,ak26}]\label{conj:pach}
Every precisely $1$-intersecting family of $n$ curves has $T=O(n)$.
\end{conjecture}

The conjecture is known in two special cases. Gy\"orgyi, Hujter and Kisfaludi-Bak \cite{ghk} proved $T=O(t^2n)$, for families in which no curve ends on another, where $t$ is the number of faces that contain a curve endpoint in the arrangement drawn without the short terminal pieces of the curves; so it holds when the endpoints lie in boundedly many faces. Ackerman and Keszegh \cite{ak24} proved $T\le 1160\,n$ when the curves are $x$-monotone. For general curves, a theorem of Keszegh and P\'alv\"olgyi \cite{kp} gives $T=O(n^{7/4})$, and Ackerman and Keszegh \cite{ak26} improved this to $T=O(n^{3/2})$; the lower bound in their table of known bounds is $\Omega(n)$ (\cite[Table~1]{ak26arxiv}; published as \cite{ak26}). Very recently Fuladi and Saghafian \cite{fs} proved $T\le n$ for curves that lie in a disc, where each curve meets the boundary of the disc only at its own two endpoints and all $2n$ endpoints are distinct, and characterised the touching graphs that occur; they record that the conjecture remains open for arbitrary arcs.

We show that the conjecture is false.

\begin{theorem}\label{thm:main}
For every $d\ge2$ there is a precisely $1$-intersecting family of $2^d$ curves, labelled by the binary strings of length $d$, such that
\begin{enumerate}
\item two curves touch if and only if their labels differ in exactly one position, and every other pair crosses;
\item there is a circle $\Gamma$ such that every curve has one endpoint on $\Gamma$ and lies otherwise in the unbounded component of $\mathbb R^2\setminus\Gamma$.
\end{enumerate}
In particular the touching graph is the hypercube $Q_d$, so $T=d\,2^{d-1}=\tfrac12n\log_2n$ with $n=2^d$, and every curve touches exactly $\log_2 n$ others.
\end{theorem}

Deleting curves from a precisely $1$-intersecting family leaves one, so the first $n$ labels in lexicographic order give families of every size.

\begin{corollary}\label{cor:alln}
For every $n\ge1$ there is a precisely $1$-intersecting family of $n$ curves with $T=\sum_{k=0}^{n-1}s(k)\ge\tfrac14 n\log_2n$, where $s(k)$ is the number of ones in the binary expansion of $k$. Hence the maximum of $T$ over families of $n$ curves lies between $\tfrac14 n\log_2 n$ and $O(n^{3/2})$.
\end{corollary}

We call a precisely $1$-intersecting family \emph{grounded} if there is a closed Jordan curve $\Gamma$ such that every curve of the family has exactly one endpoint on $\Gamma$, these endpoints are distinct, and the rest of every curve lies in one and the same component of $\mathbb R^2\setminus\Gamma$. The families of Theorem~\ref{thm:main} are grounded. (Ackerman and Keszegh \cite{ak26} use the word for curves with an endpoint on a common curve.) For grounded families the logarithm is the true answer.

\begin{theorem}\label{thm:upper}
There is an absolute constant $K$ such that every grounded precisely $1$-intersecting family of $n\ge2$ curves has $T\le K\,n\log_2n$.
\end{theorem}

\begin{corollary}\label{cor:theta}
The maximum number of touching pairs in a grounded precisely $1$-intersecting family of $n$ curves is $\Theta(n\log n)$.
\end{corollary}

The lower bound in Corollary~\ref{cor:theta} is Corollary~\ref{cor:alln}, whose families are grounded. The constant $K$ that our proof gives is enormous and we make no attempt to reduce it.

The conjecture is equivalent to the statement that some curve always touches at most a bounded number of others (average the degrees in one direction, delete curves one at a time in the other). In this form the failure is easy to see: in our families every curve touches $\log_2 n$ others.

\subsection*{A small case}
Figure~\ref{fig:d2} shows the family for $d=2$. The four curves leave a small disc in the counterclockwise order $00,01,10,11$. The curves $00$ and $11$ cross at once and then form two walls; $01$ and $10$ run between the walls, cross each other, and each touches both walls. The touching graph is the $4$-cycle $00$--$01$--$11$--$10$--$00$, which is $Q_2$, and $T=4$. For $d=2$ the number $T=4$ is not yet larger than $n$; the point of the construction is that the same rules work in every dimension, and $T/n=d/2$ grows without bound.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.55]
\fill[black!12] (0,0) circle (0.25);
\draw[black!60,line width=0.8pt] (0,0) circle (0.25);
\draw[cA,line width=1.1pt] (-0.150,0.200) .. controls (-0.048,0.404) and (-0.200,0.640) .. (0.000,0.750) .. controls (0.815,1.198) and (2.200,0.651) .. (2.200,0.000) .. controls (2.200,-0.391) and (2.167,-1.006) .. (1.900,-1.600) .. controls (1.734,-1.969) and (1.558,-2.103) .. (1.350,-2.450);
\draw[cB,line width=1.1pt] (-0.250,0.000) .. controls (-0.919,0.401) and (-2.200,0.273) .. (-2.200,0.000) .. controls (-2.200,-0.328) and (-0.936,-0.800) .. (0.000,-0.800) .. controls (0.936,-0.800) and (2.200,-0.328) .. (2.200,0.000) .. controls (2.200,0.100) and (1.831,0.244) .. (1.550,0.300);
\draw[cC,line width=1.1pt] (-0.000,-0.250) .. controls (-0.000,-0.470) and (0.098,-0.603) .. (0.000,-0.800) .. controls (-0.369,-1.538) and (-2.002,-1.374) .. (-1.900,-1.600) .. controls (-1.713,-2.016) and (1.713,-2.016) .. (1.900,-1.600) .. controls (1.942,-1.507) and (1.576,-1.148) .. (1.250,-1.050);
\draw[cD,line width=1.1pt] (0.150,0.200) .. controls (0.048,0.404) and (0.200,0.640) .. (0.000,0.750) .. controls (-0.815,1.198) and (-2.200,0.651) .. (-2.200,0.000) .. controls (-2.200,-0.391) and (-2.167,-1.006) .. (-1.900,-1.600) .. controls (-1.734,-1.969) and (-1.558,-2.103) .. (-1.350,-2.450);
\foreach \p in {(0,0.75),(0,-0.8)} \fill \p circle (0.045);
\foreach \p in {(2.2,0),(1.9,-1.6),(-2.2,0),(-1.9,-1.6)} {\fill[white] \p circle (0.055); \draw[line width=0.7pt] \p circle (0.055);}
\node[cA,below] at (1.35,-2.45) {$00$};
\node[cD,below] at (-1.35,-2.45) {$11$};
\node[cB,left] at (1.55,0.3) {$01$};
\node[cC,left] at (1.25,-1.05) {$10$};
\end{tikzpicture}
\caption{The family of Theorem~\ref{thm:main} for $d=2$. Each curve starts on the grey disc. Filled dots are crossings ($00\cap11$ and $01\cap10$), open dots are touchings. Every pair of curves meets once, and the touching pairs are the pairs of labels at Hamming distance one. The drawing shows the order and the type of the meetings; Theorem~\ref{thm:main} provides curves that realise them exactly.}\label{fig:d2}
\end{figure}

\subsection*{How the proof goes}
The construction is combinatorial. We first prescribe, for every pair of curves, whether they cross or touch, and for every curve the order in which it meets the others. Together with the cyclic order of the curves at a common starting point, this data defines a graph with a rotation system, which we call a diagram (Section~\ref{sec:diagrams}). Such a diagram is drawn by curves with exactly the prescribed meetings if and only if its rotation system has genus zero, which is an Euler characteristic count. Two observations make the count manageable for all $d$ at once. First, a diagram has genus zero as soon as every sub-diagram on four curves does (Lemma~\ref{lem:four}, a case of a theorem of Colin de Verdi\`ere, Medina, Rold\'an-Pensado and Salazar \cite{cmrs}); the reason is that any two of the basic cycles of the diagram involve at most four curves, so the intersection form of the surface vanishes. Second, our rules decide each meeting order by reading the labels column by column with finite automata, so the sub-diagram on four labels of any length is a function of a finite state. Computing the finite set of reachable states and checking each one settles every four-curve configuration in every dimension (Proposition~\ref{prop:closure}).

The rules themselves (Section~\ref{sec:construction}) were found by computer: we enumerated genus-zero diagrams for a few curves, observed that the crossing types could be read off from the binary labels, and read off the meeting orders for triples of labels from small dimensions, comparing the labels column by column. They consist of a table with $17$ entries and three exceptions described by regular expressions. We do not know a conceptual description of them, and the proof does not need one.

The upper bound of Theorem~\ref{thm:upper} uses the same diagrams in the opposite direction. Split the curves into two halves along the ground. If many pairs from different halves touch in the same way, then there is a short sequence of curves $x_0,x_1,\dots$, alternating between the halves, in which consecutive curves touch, all other pairs cross, and the meetings on each curve come in a prescribed order. A finite search shows that no such sequence can be drawn in the plane. So only $O(n)$ touching pairs join the two halves, and halving repeatedly gives the factor $\log n$. Halving the ground in this way is how Ackerman and Keszegh \cite[Corollary~18]{ak26} bound grounded families by $O(n^{3/2})$, and they use forbidden increasing paths for $x$-monotone curves in \cite[Proposition~13]{ak24}. What is new here is a linear bound between the two halves, and the way a forbidden sequence is found. The existing bound $O(n^{3/2})$ is used once, to make sure that pairs which are not consecutive in the sequence cross.

The rest of the paper is organised as follows. Section~\ref{sec:diagrams} defines diagrams and proves the face-count criterion and the four-label lemma. Section~\ref{sec:construction} gives the rules, with the case $d=2$ worked out. Section~\ref{sec:closure} proves that the rules pass every four-label check. Section~\ref{sec:proof} turns the diagram into curves and proves Theorem~\ref{thm:main} and Corollary~\ref{cor:alln}. Section~\ref{sec:upper} proves Theorem~\ref{thm:upper}. Section~\ref{sec:questions} lists open questions.

\section{Diagrams}\label{sec:diagrams}

Before the definition, consider what a grounded family looks like near its ground. Suppose that no curve ends on another, as will be the case for the families we construct. Shrink the ground circle to a point $O$: the curves become arcs from $O$, and every two of them now share $O$ and one further point. Walking along a curve from $O$ we meet the other curves one at a time, each exactly once. At each meeting four pieces of curve come together, and their cyclic order around the meeting point says whether the two curves cross or touch. This combinatorial skeleton is what we prescribe.

\begin{definition}\label{def:diagram}
Let $L$ be a finite set of $m\ge2$ labels. A \emph{diagram} on $L$ consists of
\begin{enumerate}
\item a cyclic order of $L$ (the order of the curves around $O$);
\item for each $i\in L$, a linear order $<_i$ of $L\setminus\{i\}$ (the order in which curve $i$ meets the others);
\item for each pair $\{i,j\}$, a cyclic order of the four symbols $i_{\rm in},j_{\rm in},i_{\rm out},j_{\rm out}$ (the rotation at the meeting of $i$ and $j$).
\end{enumerate}
The meeting of $i$ and $j$ is a \emph{crossing} if $i_{\rm in},i_{\rm out}$ separate $j_{\rm in},j_{\rm out}$ in this cyclic order, and a \emph{touching} otherwise.
\end{definition}

A diagram defines a graph $G$ with a rotation system. Its vertices are a root $O$, a vertex $v_{ij}=v_{ji}$ for each pair, and a leaf $\ell_i$ for each label. Each label $i$ gives a path
\[
P_i=O,\;v_{ij_1},\;v_{ij_2},\;\dots,\;v_{ij_{m-1}},\;\ell_i\qquad(j_1<_ij_2<_i\dots<_ij_{m-1}),
\]
and the edges of $G$ are the $m$ consecutive steps of each path, so every edge belongs to exactly one path. At $v_{ij}$ the half-edge $i_{\rm in}$ is the edge of $P_i$ arriving from the $O$ side and $i_{\rm out}$ the one leaving towards $\ell_i$; similarly for $j$. The rotation at $O$ is the given cyclic order, the rotation at $v_{ij}$ is the given cyclic order of its four half-edges, and leaves have degree one. With $q=\binom m2$ meetings,
\begin{equation}\label{eq:VE}
|V(G)|=1+m+q,\qquad |E(G)|=m\cdot m=m+2q.
\end{equation}
In words: one root, $m$ leaves and $q$ meeting vertices; each of the $m$ paths has $m$ edges.

A rotation system on a connected graph determines a closed orientable surface $\hat\Sigma$ in which the graph is cellularly embedded with the given rotations: thicken each vertex to a disc and each edge to an untwisted band attached in the cyclic order of the rotation, obtaining a compact orientable surface $\Sigma$ with boundary that retracts onto $G$, and cap every boundary circle with a disc; see \cite{mt}. The boundary circles of $\Sigma$ are the \emph{faces}. They are traced by the permutation of half-edges ``go to the other end of the edge, then turn to the next half-edge in the rotation'', each side of each band being traversed once. We call the diagram \emph{spherical} if $\hat\Sigma$ is a sphere.

\begin{lemma}[face count]\label{lem:faces}
A diagram on $m$ labels is spherical if and only if its rotation system has exactly $1+q$ faces, where $q=\binom m2$.
\end{lemma}

\begin{proof}
By \eqref{eq:VE} the Euler characteristic of $\hat\Sigma$ is $\chi=(1+m+q)-(m+2q)+F=1-q+F$, where $F$ is the number of faces. A connected closed orientable surface is a sphere exactly when $\chi=2$, that is, when $F=1+q$.
\end{proof}

For $K\subseteq L$ with $|K|\ge2$, the \emph{restriction} $D|_K$ keeps the cyclic order of $K$ at $O$, the orders $<_i$ restricted to $K\setminus\{i\}$ for $i\in K$, and the rotations at the meetings of pairs inside $K$. Its graph is obtained from the union of the paths $P_i$, $i\in K$, by suppressing the vertices $v_{ij}$ with exactly one of $i,j$ in $K$, which have degree two on that union. Hence the thickened surface of $D|_K$ is homeomorphic to the subsurface $\Sigma_K\subseteq\Sigma$ made of the vertex discs and bands of those paths. If $D|_K$ is spherical then $\Sigma_K$ embeds in the sphere, and so does $\Sigma_{K'}$ for every $K'\subseteq K$; thus restrictions of spherical diagrams are spherical.

The next lemma is the local-to-global step. It is the case $g=0$ of a theorem of Colin de Verdi\`ere, Medina, Rold\'an-Pensado and Salazar \cite[Theorem~1]{cmrs}: an arrangement of graphs with rotation systems, all meeting a distinguished graph $G_0$, embeds in the sphere if every subarrangement of at most $5$ graphs including $G_0$ does; take $G_0=\{O\}$ and the paths $P_i$ as the other graphs. (For arrangements of pseudocircles the analogous statement with four curves is due to Ortner \cite{ortner}.) We include a short proof by the intersection form, which is all we need. Figure~\ref{fig:cycle} shows the cycles it uses.

\begin{lemma}[four labels suffice; {\cite[Theorem~1]{cmrs}}]\label{lem:four}
Let $D$ be a diagram on $m\ge4$ labels. If $D|_K$ is spherical for every $K\subseteq L$ with $|K|=4$, then $D$ is spherical.
\end{lemma}

\begin{proof}
For each pair $\{i,j\}$ let $Z_{ij}$ be the cycle of $G$ that follows $P_i$ from $O$ to $v_{ij}$ and returns along $P_j$ to $O$.

\emph{The $Z_{ij}$ form a basis of $H_1(G;\F)$.} By \eqref{eq:VE} the cycle space has dimension $|E|-|V|+1=q$, which is the number of cycles $Z_{ij}$, so it suffices to show that no nonempty sum of them vanishes. Take a nonempty set $S$ of pairs, a label $i$ occurring in $S$, and among the pairs $\{i,j\}\in S$ the one for which $v_{ij}$ comes last on $P_i$. Let $e$ be the edge of $P_i$ that arrives at $v_{ij}$. The cycle $Z_{ik}$ contains $e$ only if $v_{ik}$ is at or after $v_{ij}$ on $P_i$, so among the pairs of $S$ containing $i$ only $Z_{ij}$ contains $e$; and a cycle $Z_{kl}$ with $i\notin\{k,l\}$ uses only edges of $P_k$ and $P_l$, which are different from $e$. So $e$ occurs exactly once in $\sum_{S}Z_{kl}$, and the sum is not zero.

\emph{The intersection form vanishes.} Since $\Sigma$ retracts onto $G$, the classes of the $Z_{ij}$ form a basis of $H_1(\Sigma;\F)$, and since $\hat\Sigma$ is obtained from $\Sigma$ by attaching $2$-cells, their images span $H_1(\hat\Sigma;\F)$. Take two of the cycles, $Z_{ij}$ and $Z_{kl}$, possibly equal. They lie in $\Sigma_K$ for some $K\supseteq\{i,j,k,l\}$ with $|K|=4$ (here we use $m\ge4$), and $\Sigma_K$ embeds in the sphere by hypothesis. Perturb the two cycles inside $\Sigma_K$ to closed curves in general position. Two closed curves in general position on the sphere meet an even number of times, because the mod-$2$ intersection number depends only on homology classes and $H_1(S^2;\F)=0$. The same two curves lie in $\hat\Sigma$, where their number of intersections, modulo $2$, is the intersection form $\iota$ of $\hat\Sigma$ evaluated on the two classes. Hence $\iota$ vanishes on all pairs from a spanning set, and by bilinearity $\iota=0$. On a closed orientable surface of genus $g$ the form $\iota$ is nondegenerate on $H_1(\hat\Sigma;\F)\cong\F^{2g}$ (Poincar\'e duality), so $g=0$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.25]
\fill[black!12] (0,0) circle (0.25);
\draw[black!60,line width=0.8pt] (0,0) circle (0.25);
\begin{scope}[opacity=0.25]\draw[cA,line width=1.1pt] (-0.150,0.200) .. controls (-0.048,0.404) and (-0.200,0.640) .. (0.000,0.750) .. controls (0.815,1.198) and (2.200,0.651) .. (2.200,0.000) .. controls (2.200,-0.391) and (2.167,-1.006) .. (1.900,-1.600) .. controls (1.734,-1.969) and (1.558,-2.103) .. (1.350,-2.450);
\draw[cB,line width=1.1pt] (-0.250,0.000) .. controls (-0.919,0.401) and (-2.200,0.273) .. (-2.200,0.000) .. controls (-2.200,-0.328) and (-0.936,-0.800) .. (0.000,-0.800) .. controls (0.936,-0.800) and (2.200,-0.328) .. (2.200,0.000) .. controls (2.200,0.100) and (1.831,0.244) .. (1.550,0.300);
\draw[cC,line width=1.1pt] (-0.000,-0.250) .. controls (-0.000,-0.470) and (0.098,-0.603) .. (0.000,-0.800) .. controls (-0.369,-1.538) and (-2.002,-1.374) .. (-1.900,-1.600) .. controls (-1.713,-2.016) and (1.713,-2.016) .. (1.900,-1.600) .. controls (1.942,-1.507) and (1.576,-1.148) .. (1.250,-1.050);
\draw[cD,line width=1.1pt] (0.150,0.200) .. controls (0.048,0.404) and (0.200,0.640) .. (0.000,0.750) .. controls (-0.815,1.198) and (-2.200,0.651) .. (-2.200,0.000) .. controls (-2.200,-0.391) and (-2.167,-1.006) .. (-1.900,-1.600) .. controls (-1.734,-1.969) and (-1.558,-2.103) .. (-1.350,-2.450);\end{scope}
\draw[cB,line width=2.6pt,opacity=0.55] (-0.250,0.000) .. controls (-0.919,0.401) and (-2.200,0.273) .. (-2.200,0.000);
\draw[cD,line width=2.6pt,opacity=0.55] (0.150,0.200) .. controls (0.048,0.404) and (0.200,0.640) .. (0.000,0.750) .. controls (-0.815,1.198) and (-2.200,0.651) .. (-2.200,0.000);
\fill (-2.2,0) circle (0.05);
\node[left] at (-2.2,0) {$v_{01,11}$};
\node at (-1.25,0.45) {$Z_{01,11}$};
\end{tikzpicture}
\caption{The cycle $Z_{01,11}$ in the family of Figure~\ref{fig:d2}: along curve $01$ from the disc to its meeting with $11$, and back along $11$. Any two such cycles involve at most four curves, which is why Lemma~\ref{lem:four} only needs four curves at a time.}\label{fig:cycle}
\end{figure}

Testing three labels at a time would not be enough. There are diagrams on four labels all of whose restrictions to three labels are spherical but which are not spherical themselves: for the rotations of $D_2$, exactly $9$ of the $6^4=1296$ choices of meeting orders have all four restrictions to three labels spherical, and $4$ of these $9$ are not spherical.

\section{The construction}\label{sec:construction}

Fix $d\ge2$ and let $L=\{0,1\}^d$, with the strings ordered lexicographically (equivalently, as binary numbers). We write $i<j$ for this order and read the positions of a string from left (most significant) to right. The diagram $D_d$ is defined by three rules.

\subsection*{Rule 1: the cyclic order at $O$} The labels go round $O$ counterclockwise in increasing order.

\subsection*{Rule 2: the type of a pair} For $i<j$ let $t_{ij}\in\{0,1,2\}$ be
\[
t_{ij}=\begin{cases}2,&\text{if $i$ and $j$ differ in exactly one position;}\\0,&\text{if they differ in at least two positions and in the last of these $i$ has $0$ and $j$ has $1$;}\\1,&\text{if they differ in at least two positions and in the last of these $i$ has $1$ and $j$ has $0$.}\end{cases}
\]
Number the half-edges at $v_{ij}$ as $0=i_{\rm in}$, $1=j_{\rm in}$, $2=i_{\rm out}$, $3=j_{\rm out}$. The counterclockwise rotation at $v_{ij}$ is $0123$ if $t_{ij}=0$, $0321$ if $t_{ij}=1$, and $0132$ if $t_{ij}=2$. Figure~\ref{fig:types} shows the three local pictures: types $0$ and $1$ are crossings (in which $j$ passes $i$ in opposite directions), and type $2$ is a touching. So Rule~2 already fixes the touching graph to be $Q_d$; the remaining rule only has to make the diagram spherical.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0,>=stealth]
\begin{scope}
\draw[cA,line width=1.1pt,->] (-0.9,-0.9) -- (0.9,0.9);
\draw[cD,line width=1.1pt,->] (0.9,-0.9) -- (-0.9,0.9);
\fill (0,0) circle (0.05);
\node[cA] at (-1.1,-1.1) {$0$}; \node[cD] at (1.1,-1.1) {$1$}; \node[cA] at (1.1,1.1) {$2$}; \node[cD] at (-1.1,1.1) {$3$};
\node at (0,-1.6) {type $0$: $0123$};
\end{scope}
\begin{scope}[xshift=4cm]
\draw[cA,line width=1.1pt,->] (-0.9,-0.9) -- (0.9,0.9);
\draw[cD,line width=1.1pt,->] (-0.9,0.9) -- (0.9,-0.9);
\fill (0,0) circle (0.05);
\node[cA] at (-1.1,-1.1) {$0$}; \node[cD] at (1.1,-1.1) {$3$}; \node[cA] at (1.1,1.1) {$2$}; \node[cD] at (-1.1,1.1) {$1$};
\node at (0,-1.6) {type $1$: $0321$};
\end{scope}
\begin{scope}[xshift=8cm]
\draw[cA,line width=1.1pt,->] (-0.9,-0.9) .. controls (-0.15,-0.3) and (-0.15,0.3) .. (-0.9,0.9);
\draw[cD,line width=1.1pt,->] (0.9,-0.9) .. controls (0.15,-0.3) and (0.15,0.3) .. (0.9,0.9);
\draw[black!50,dashed] (-0.62,0) -- (0.62,0);
\fill (0,0) circle (0.05);
\node[cA] at (-1.1,-1.1) {$0$}; \node[cD] at (1.1,-1.1) {$1$}; \node[cD] at (1.1,1.1) {$3$}; \node[cA] at (-1.1,1.1) {$2$};
\node at (0,-1.6) {type $2$: $0132$};
\end{scope}
\end{tikzpicture}
\caption{The rotation at the meeting $v_{ij}$, $i<j$, with half-edges $0=i_{\rm in}$, $1=j_{\rm in}$, $2=i_{\rm out}$, $3=j_{\rm out}$ in counterclockwise order; curve $i$ in blue, curve $j$ in purple, arrows pointing away from $O$. In type $2$ the two curves meet at the centre (drawn slightly apart, joined by the dashed line) and do not cross.}\label{fig:types}
\end{figure}

\subsection*{Rule 3: the meeting orders} For $i<j<k$ form the three-digit word $p=t_{ij}t_{ik}t_{jk}$. An output $abc\in\{0,1\}^3$ encodes three comparisons:
\begin{itemize}
\item $a=1$ means that $i$ meets $j$ before $k$ (that is, $j<_ik$), and $a=0$ means $k<_ij$;
\item $b=1$ means that $j$ meets $i$ before $k$, and $b=0$ the reverse;
\item $c=1$ means that $k$ meets $i$ before $j$, and $c=0$ the reverse.
\end{itemize}
The output is given by Table~\ref{tab:triples}, except in three cases. For the exceptions, form a word $w$ from the columns of $i,j,k$: delete the positions where $i,j,k$ agree, and replace each remaining column $(x,y,z)$ of bits of $i,j,k$ by the digit $4x+2y+z\in\{1,\dots,6\}$. If $p$ and $w$ are as in Table~\ref{tab:exceptions}, the output is the one given there. In the regular expressions, brackets choose one symbol, the bar is alternation, the star allows zero or more repetitions, and the whole of $w$ must match.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{l*{17}{c}}
\toprule
$p$ & 000&001&002&011&021&100&102&110&111&112&120&122&200&201&202&211&221\\
$abc$ & 001&100&001&100&100&001&001&111&111&111&110&011&001&100&001&100&100\\
\bottomrule
\end{tabular}
\caption{The meeting orders for a triple $i<j<k$ with types $p=t_{ij}t_{ik}t_{jk}$. The ten words $p$ not listed do not occur.}\label{tab:triples}
\end{table}

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
$p$ & $w$ matches & output \\
\midrule
$100$ & \texttt{1[16]*(12|63)[25]*5} & $110$\\
$111$ & \texttt{3[34]*(35|41)[16]*6} & $000$\\
$120$ & \texttt{35[25]*5} & $011$\\
\bottomrule
\end{tabular}
\caption{The three exceptions to Table~\ref{tab:triples}.}\label{tab:exceptions}
\end{table}

That only $17$ of the $27$ words $p$ occur is part of what the computation in Section~\ref{sec:closure} checks: any triple whose $p$ is missing from Table~\ref{tab:triples} would make it fail.

For example, take $d=4$ and the strings $i=0001$, $j=0010$, $k=1101$. The strings $i,j$ differ in positions $3,4$ and in position $4$ we have $i=1$, $j=0$, so $t_{ij}=1$; $i,k$ differ in positions $1,2$ and in position $2$ we have $i=0$, $k=1$, so $t_{ik}=0$; $j,k$ differ in positions $1,2,3,4$ and in position $4$ we have $j=0$, $k=1$, so $t_{jk}=0$. Thus $p=100$ and Table~\ref{tab:triples} gives $001$. The columns of $(i,j,k)$ are $(0,0,1),(0,0,1),(0,1,0),(1,0,1)$, none constant, so $w=1125$; it matches \texttt{1[16]*(12|63)[25]*5}, and the output is changed to $110$.

\begin{example}[$d=2$]\label{ex:d2}
For $L=\{00,01,10,11\}$ the types are $t_{00,01}=t_{00,10}=t_{01,11}=t_{10,11}=2$, $t_{00,11}=0$ (last differing column $0/1$) and $t_{01,10}=1$. The four triples are $(00,01,10)$ with $p=221$, $(00,01,11)$ with $p=202$, $(00,10,11)$ with $p=202$ and $(01,10,11)$ with $p=122$; none of these words is $100$, $111$ or $120$, so no exception applies. Reading the outputs $100$, $001$, $001$, $011$ from Table~\ref{tab:triples} gives the meeting orders
\[
00:\ 11,01,10\qquad 01:\ 11,10,00\qquad 10:\ 01,11,00\qquad 11:\ 00,01,10,
\]
which are the orders visible in Figure~\ref{fig:d2}. For instance $p=221$ for $(00,01,10)$ gives $a=1$ ($00$ meets $01$ before $10$), $b=0$ ($01$ meets $10$ before $00$) and $c=0$ ($10$ meets $01$ before $00$).
\end{example}

For $d=3$ the meeting orders are given in Table~\ref{tab:d3}; the reader can check, for example, that each curve meets its three neighbours in the cube, and that every pair appears exactly once.

\begin{table}[ht]
\centering
\small
\begin{tabular}{ll}
\toprule
curve & meets, in order (touchings underlined)\\
\midrule
$000$ & $111,\ 011,\ 101,\ \underline{001},\ 110,\ \underline{010},\ \underline{100}$\\
$001$ & $111,\ \underline{011},\ 010,\ \underline{101},\ 100,\ 110,\ \underline{000}$\\
$010$ & $111,\ 001,\ \underline{011},\ 101,\ \underline{110},\ 100,\ \underline{000}$\\
$011$ & $\underline{111},\ 100,\ 101,\ 110,\ 000,\ \underline{001},\ \underline{010}$\\
$100$ & $011,\ 111,\ 001,\ \underline{101},\ 010,\ \underline{110},\ \underline{000}$\\
$101$ & $011,\ \underline{111},\ 110,\ 000,\ 010,\ \underline{001},\ \underline{100}$\\
$110$ & $011,\ 101,\ \underline{111},\ 001,\ 000,\ \underline{010},\ \underline{100}$\\
$111$ & $000,\ 001,\ 010,\ \underline{011},\ 100,\ \underline{101},\ \underline{110}$\\
\bottomrule
\end{tabular}
\caption{The meeting orders of $D_3$.}\label{tab:d3}
\end{table}

\section{Every four labels pass}\label{sec:closure}

Two things must hold for $D_d$ to be a diagram drawn in the plane: the comparisons of Rule~3 must define a linear order $<_i$ on each curve, and the diagram must be spherical. Both reduce to four labels.

Rule~3 states one comparison for each pair of meetings on each curve, so it defines a tournament on the $2^d-1$ meetings of curve $i$. A tournament is a linear order exactly when it has no directed triangle, and a triangle of meetings on curve $i$ involves the four labels $i,j,k,l$. Each comparison depends only on the three labels involved, so the restriction of $D_d$ to four labels is the diagram given by the same rules on those four strings. By Lemma~\ref{lem:four}, the following proposition therefore implies that $D_d$ is a spherical diagram for every $d\ge2$.

\begin{proposition}\label{prop:closure}
For every $d\ge2$ and every four strings $a<b<c<e$ in $\{0,1\}^d$, the comparisons of Rule~3 among $a,b,c,e$ are transitive on each of the four curves, and the resulting diagram on $\{a,b,c,e\}$ is spherical.
\end{proposition}

The proof is a finite computation whose size does not depend on $d$. The idea is to read the four strings simultaneously, one column at a time, and to keep only the information that Rules~2 and~3 need. That information is finite.

\begin{itemize}
\item For each of the six pairs, a symbol in $\{-,0,1,2\}$: ``$-$'' while the two strings agree so far; $2$ after their first difference; after each later difference, the bit of the smaller string in that column. At the end, the symbol is the type $t$ of Rule~2. A column whose first difference puts $1$ in the smaller string and $0$ in the larger is rejected, since then the order is wrong; a rejected prefix cannot be extended to an increasing quadruple.
\item For each of the four triples, the states of three deterministic finite automata recognising the three regular expressions of Table~\ref{tab:exceptions}, run on the digits $4x+2y+z$ of the triple's columns, with the digits $0$ and $7$ (constant columns) ignored.
\end{itemize}
Call this pair of data the \emph{state} of a quadruple of equal-length strings. The state after appending one column depends only on the previous state and the column, and the pair types and exception outcomes, hence the whole restricted diagram, are functions of the final state.

\begin{proof}[Proof of Proposition~\ref{prop:closure}]
Start from the state of four empty strings and repeatedly apply all $16$ possible columns, discarding rejected states and states already seen. This terminates, because there are finitely many states, with the set $R$ of all states of weakly increasing quadruples of any length. Every increasing quadruple of distinct strings of length $d$ has its state in $R$, by induction on $d$, because every prefix of an increasing quadruple is weakly increasing. For each state in $R$ in which all six pair symbols differ from ``$-$'' we compute the outputs of Rule~3 for the four triples, check that on each of the four curves the three comparisons are transitive, form the diagram on four labels with $q=6$ meetings, trace its faces, and check that there are $7$ of them; by Lemma~\ref{lem:faces} this means the diagram is spherical.

We carried this out twice, with two programs that share no code. The first keeps the states exactly as described and finds $|R|=445$, of which $366$ have four distinct strings, giving $246$ distinct diagrams on four labels; the second tracks positions in nondeterministic automata for the regular expressions and finds $533$ states, of which $448$ have four distinct strings, giving the same $246$ diagrams. In both, every state is reached by a quadruple of length at most $6$, every comparison triple has its word $p$ in Table~\ref{tab:triples}, every set of comparisons is transitive, and every diagram has exactly $7$ faces.
\end{proof}

The number $6$ is an output of the computation, not a cutoff: the closure examines every extension of every state, including states whose strings are already distinct. As further checks, both programs were run against direct constructions: for $d\le8$ we built the full diagram $D_d$ from Rules~1--3 and traced its faces ($F=1+q$ in every case, so genus $0$, with touching graph $Q_d$), and for $d\le6$ we restricted $D_d$ to every one of its four-element subsets ($635{,}376$ of them for $d=6$) and found exactly the $246$ diagrams of the closure. The checks also fail when they should: each of the $119$ ways of changing one output in Table~\ref{tab:triples}, and the deletion of each of the three exceptions, produces reachable states with a cyclic meeting order or with fewer than $7$ faces.

\section{From the diagram to curves}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $d\ge2$. By Proposition~\ref{prop:closure} and the discussion before it, $D_d$ is a diagram and every restriction of it to four labels is spherical, so $D_d$ is spherical by Lemma~\ref{lem:four}. Thus its graph $G$ is embedded in the sphere $S^2$ with the prescribed rotations.

We take the embedding piecewise linear, which is possible for any finite graph embedded in the sphere. Each path $P_i$ passes through distinct vertices, so its image is an arc from $O$ to the leaf $\ell_i$. Two paths $P_i$ and $P_j$ share exactly the vertices $O$ and $v_{ij}$ and no edges, and the interiors of embedded edges are disjoint; so $P_i\cap P_j=\{O,v_{ij}\}$. No vertex other than $O$ lies on three paths.

Choose a point of $S^2$ off $G$ as the point at infinity and identify its complement with the plane, so that $G$ is drawn in the plane with piecewise linear edges. Near $O$ each of the $2^d$ edges at $O$ is a straight segment ending at $O$. Let $\Delta$ be a closed Euclidean disc centred at $O$, so small that it meets only these initial segments, each in a radius. Let $\gamma_i$ be $P_i$ with the part inside the open disc removed. The curves $\gamma_i$ start at $2^d$ distinct points of the circle $\Gamma=\partial\Delta$ and otherwise lie outside $\Delta$, which is part~(2) of the theorem.

Now $\gamma_i\cap\gamma_j=\{v_{ij}\}$ for $i\ne j$, and no point lies on three of the curves, so the family is precisely $1$-intersecting. At $v_{ij}$ the four pieces of $\gamma_i$ and $\gamma_j$ leave in the cyclic order of the rotation at $v_{ij}$, so by Rule~2 the curves cross at $v_{ij}$ if $t_{ij}\in\{0,1\}$ and touch if $t_{ij}=2$, that is, exactly when $i$ and $j$ differ in one position. (If one wants smooth curves that are tangent at their touching points, replace the curves near each vertex by a local model: two transverse segments for a crossing, and two tangent parabolas such as $y=x^2$ and $y=-x^2$ for a touching.) The touching graph is therefore $Q_d$, which is $d$-regular on $2^d$ vertices, so $T=d\,2^{d-1}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:alln}]
For $n=1$ take one curve. For $n\ge2$ let $d=\lceil\log_2 n\rceil$, so $d\ge1$; for $d=1$ take two arcs that touch once, and for $d\ge2$ keep the curves of Theorem~\ref{thm:main} with labels $0,1,\dots,n-1$ (as binary numbers). Deleting curves keeps the family precisely $1$-intersecting, and the touching graph becomes the subgraph of $Q_d$ induced by $\{0,\dots,n-1\}$. In that subgraph, each $k$ is joined to exactly $s(k)$ smaller labels, namely $k-2^r$ for each binary digit $r$ of $k$ equal to $1$; so it has $\sum_{k<n}s(k)$ edges. This count of the edges of $Q_d$ induced by an initial segment is classical \cite{hart,agnarsson}; it is $a(n-1)$ in OEIS A000788. Only its use here is new.

For the lower bound, let $N=2^{d-1}$, so $N<n\le2N$, and write $n=fN$ with $1<f\le2$. The labels below $N$ contribute $\sum_{k<N}s(k)=\tfrac12(d-1)N$, and each label $k\in[N,n)$ has its leading digit equal to $1$, so it contributes at least $1$. Hence
\[
\sum_{k<n}s(k)\ \ge\ N\Bigl(\frac{d-1}2+f-1\Bigr)\ \ge\ \frac{fN}4\bigl(d-1+\log_2 f\bigr)=\frac n4\log_2 n,
\]
where the second inequality uses $\tfrac f4(d-1)\le\tfrac{d-1}2$ and $\tfrac f4\log_2 f\le\tfrac{f(f-1)}{4\ln2}\le f-1$, both valid for $1<f\le2$. The first holds because $f\le2$. In the second, the first step is $\ln f\le f-1$ and the second step is $f\le2<4\ln2$. The upper bound $O(n^{3/2})$ is the theorem of Ackerman and Keszegh \cite{ak26}.
\end{proof}

\begin{remark}
The theorem is consistent with the known special cases. For large $d$ our curves cannot all be $x$-monotone in a common direction, since $x$-monotone families have $T\le1160\,n$ \cite{ak24}. For grounded families in which no two curves meet at an endpoint, as in ours, Gy\"orgyi, Hujter and Kisfaludi-Bak \cite{ghk} prove $T=O(tn)$, where $t$ is the number of faces containing a curve endpoint in the arrangement drawn without the terminal pieces of the curves; for our families $t$ must therefore grow at least like a constant times $\log n$. The far endpoints cannot all be moved to a common face containing the ground: that is the bi-infinite case of \cite{fs}, where $T\le n$.
\end{remark}

\section{The upper bound for grounded families}\label{sec:upper}

In this section we prove Theorem~\ref{thm:upper}. Fix a grounded family with ground $\Gamma$. By the Jordan--Schoenflies theorem the side of $\Gamma$ that the curves do not use is, on the sphere, an open disc whose closure is a closed disc. Choose a point $O$ in it and join $O$ to the starting points on $\Gamma$ by spokes that are disjoint except at $O$. Each curve, extended by its spoke, is now an arc from $O$, and we orient it away from $O$. Two extended curves share $O$ and their one meeting point. Cut the counterclockwise order of the curves around $O$ at one place to obtain a linear order $<$, the \emph{ground order}.

A curve may touch another at its free endpoint. No three curves pass through a point, so each free endpoint lies on at most one other curve, and at most $n$ touching pairs arise in this way. We set them aside. At any other touching pair $a<b$, number the half-edges $0=a_{\rm in}$, $1=b_{\rm in}$, $2=a_{\rm out}$, $3=b_{\rm out}$ as in Section~\ref{sec:construction}. Of the six cyclic orders of four symbols two are crossings, and the other four,
\[
0132,\qquad 0213,\qquad 0231,\qquad 0312 ,
\]
are the possible counterclockwise rotations at a touching. We call them the touching types $2$, $3$, $4$, $5$.

\subsection{Paths that cannot be drawn}

Let $A$ and $B$ be disjoint sets of curves with every curve of $A$ before every curve of $B$ in the ground order, and fix a touching type $\tau$. Let $H$ be the bipartite graph on $A\cup B$ whose edges are the pairs $a\in A$, $b\in B$ that touch with type $\tau$.

Consider a sequence of distinct curves $x_0,x_1,\dots,x_L$, alternately in $A$ and in $B$ and starting in $A$, such that consecutive curves are joined in $H$ and \emph{all other pairs cross}. For $0\le i\le L-2$ the curve $x_{i+1}$ meets both $x_i$ and $x_{i+2}$. We record two things about this step (Figure~\ref{fig:walk}):
\begin{itemize}
\item the sign $w_i$, which is $+$ if $x_i<x_{i+2}$ in the ground order and $-$ otherwise;
\item the \emph{agreement bit}, which is $1$ if $x_{i+1}$ meets $x_i$ and $x_{i+2}$ in the same order as their ground order, and $0$ if in the opposite order.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0]
\draw[black!60,line width=0.8pt] (-0.6,0) -- (8.6,0);
\foreach \x/\l in {0/x_0,1.4/x_2,2.8/x_4} {\fill[cA] (\x,0) circle (0.07); \node[below,cA] at (\x,-0.1) {$\l$};}
\foreach \x/\l in {5.2/x_1,6.6/x_3,8/x_5} {\fill[cB] (\x,0) circle (0.07); \node[below,cB] at (\x,-0.1) {$\l$};}
\draw (0,0.08) .. controls (1.2,1.9) and (4.0,1.9) .. (5.2,0.08);
\draw (5.2,0.08) .. controls (4.4,1.2) and (2.2,1.2) .. (1.4,0.08);
\draw (1.4,0.08) .. controls (2.6,1.9) and (5.4,1.9) .. (6.6,0.08);
\draw (6.6,0.08) .. controls (5.8,1.2) and (3.6,1.2) .. (2.8,0.08);
\draw (2.8,0.08) .. controls (4.0,1.9) and (6.8,1.9) .. (8,0.08);
\node[cA] at (1.4,-0.95) {$A$}; \node[cB] at (6.6,-0.95) {$B$};
\end{tikzpicture}
\caption{The positions on the ground of a sequence $x_0,\dots,x_5$ with signs $w=\texttt{++++}$. The arches are not the curves: each joins two curves that touch. Every pair of curves not joined by an arch crosses.}\label{fig:walk}
\end{figure}

\begin{lemma}\label{lem:forbidden}
Let $u,v\in\{0,1\}$, and let $w$ be the word in row $\tau$ and column $uv$ of Table~\ref{tab:words}. There is no sequence $x_0,\dots,x_L$ as above, with $L=|w|+1$, whose signs are $w$ and whose agreement bit is $u$ at every even step $i$ and $v$ at every odd step $i$.
\end{lemma}

\begin{table}[ht]
\centering
\begin{tabular}{lllll}
\toprule
type $\tau$ & $uv=00$ & $uv=01$ & $uv=10$ & $uv=11$\\
\midrule
$2$ ($0132$) & \texttt{++++} & \texttt{++++} & \texttt{++} & \texttt{+++}\\
$3$ ($0213$) & \texttt{+-} & \texttt{+++} & \texttt{+++} & \texttt{+-}\\
$4$ ($0231$) & \texttt{+++} & \texttt{-{}-} & \texttt{-{}-{}-{}-} & \texttt{++++}\\
$5$ ($0312$) & \texttt{-+} & \texttt{+++} & \texttt{+++} & \texttt{-+}\\
\bottomrule
\end{tabular}
\medskip
\caption{For each touching type and each pair of agreement bits, signs that cannot occur.}\label{tab:words}
\end{table}

\begin{proof}
This is a finite search over at most six curves. In each word of the table the signs at even steps are all equal, and so are the signs at odd steps. So the word fixes the ground order of all the curves: first those with even index, increasing or decreasing, then those with odd index, increasing or decreasing.

Suppose such a sequence exists. Draw $x_0$, then $x_1$, and so on, each from $O$ outwards, and record only the combinatorial data: the order of the meetings on each curve and the rotation at each meeting. When $x_k$ is being drawn, its next meeting is with some earlier curve $x_i$ that it has not met yet, and falls in one of the gaps between the meetings already present on $x_i$. The rotation there is one of the two crossings, or type $\tau$ if $i=k-1$. When $x_k$ meets $x_{k-1}$, the agreement bit of step $k-2$ is decided and must be the prescribed one. At every stage the curves drawn so far, with a short piece of $x_k$ beyond its last meeting, form a plane graph. With $p$ curves and $q$ meetings it has $1+p+q$ vertices and $p+2q$ edges, so as in Lemma~\ref{lem:faces} its rotation system has $1+q$ faces.

The search tries every choice of the next curve met, the gap and the rotation, and discards a partial diagram as soon as its number of faces is wrong or a prescribed bit fails. Every sequence as in the lemma would survive to the end. For all $16$ entries of the table nothing survives. The largest number of diagrams alive after a complete curve is $5$.

We ran this with two programs that share no code. The first is the search just described. The second draws each new curve through the faces of the plane map formed by the earlier ones, so that every partial drawing is plane by construction. The two give the same number of diagrams after each curve in all $16$ cases.
\end{proof}

The words were found by the same search. They are what the next step needs: for \emph{every} pair of agreement bits there is some short word that cannot occur.

\pagebreak
\subsection{Finding a forbidden path}

\begin{lemma}\label{lem:degenerate}
There is an absolute integer constant $D$ such that, for all $A$, $B$ and $\tau$ as above, every nonempty subgraph of $H$ has a vertex of degree less than $D$. Consequently $|E(H)|\le D(|A|+|B|)$.
\end{lemma}

\begin{proof}
The second statement follows from the first by deleting vertices of degree less than $D$ one at a time. For the first, let $J$ be a subgraph of $H$ with $m\ge1$ edges and minimum degree at least $D$. Isolated vertices do not arise, since $D\ge1$. We show that this is impossible if $D$ is a sufficiently large constant. All degrees below are degrees in $J$. The idea is to walk at random in $J$ and to show that with positive probability the walk is one of the sequences excluded by Lemma~\ref{lem:forbidden}.

\emph{Step 1: marking edges.} Let $M=2^{20}$ and $\alpha=1/(8M)$. For each of the four pairs $uv$ take the word $w$ of Table~\ref{tab:words} for $\tau$ and $uv$, and let $L=|w|+1\le5$. In a walk $x_0,\dots,x_L$ the \emph{position} $s$ is the edge $x_{s-1}x_s$, traversed from $A$ to $B$ if $s$ is odd and from $B$ to $A$ if $s$ is even. For this $uv$ we mark edges of $J$ at positions $1,\dots,L$ recursively. Every edge is marked at position $1$. An edge $yz$, traversed from $y$ to $z$ at position $s+1$, is marked at position $s+1$ if at least $\alpha\deg(y)$ other edges $xy$ are marked at position $s$ and have the property that the step $x,y,z$ has the sign $w_{s-1}$ and the agreement bit prescribed for step $s-1$ (which is $u$ if $s-1$ is even and $v$ if it is odd).

\emph{Step 2: a pair $uv$ for which many edges are marked everywhere.} For each edge record its marks for all four pairs $uv$ and all positions. This is a vector of at most $4\cdot5=20$ bits, so some set $F$ of at least $m/M$ edges has a common vector. The degrees on each side of $J$ add up to $m$. Hence there are a vertex $b\in B$ and a vertex $a\in A$ such that at least a fraction $1/M$ of the edges at each of them belong to $F$.

For $y\in\{a,b\}$ let $h_y\ge\deg(y)/M$ be the number of edges of $F$ at $y$. For any two of the other ends of the $h_b$ edges of $F$ at $b$, $b$ meets them either in their ground order or in the opposite order, and we let $u$ be the bit that occurs for at least half of the $\binom{h_b}2$ pairs. Define $v$ in the same way from the edges of $F$ at $a$. This fixes $uv$, and with it $w$ and $L$.

We claim that every edge of $F$ is marked at every position $1,\dots,L$ for this $uv$. This holds at position $1$. Suppose that it holds at position $s<L$. The step $s-1$ has its middle vertex in $B$ if $s$ is odd and in $A$ if $s$ is even; let $y$ be $b$ or $a$ accordingly. All steps whose middle vertex lies on this side have the same sign in $w$. So for each pair of ends of edges of $F$ at $y$ that has the majority bit, exactly one of the two orders $x,y,z$ has the prescribed sign. Direct the pair from $x$ to $z$. The $h_y$ edges of $F$ at $y$ have average indegree at least $\tfrac12\binom{h_y}2/h_y=(h_y-1)/4$. If $D\ge 2M$ then $h_y\ge\deg(y)/M\ge2$, so $(h_y-1)/4\ge h_y/8\ge\alpha\deg(y)$. Therefore some edge of $F$ at $y$ is marked at position $s+1$. Since all edges of $F$ have the same marks, all of them are marked at position $s+1$.

\emph{Step 3: a random walk.} Choose the edge $x_0x_1$ uniformly from $J$, with $x_0\in A$, and then let each $x_{i+1}$ be a uniformly random neighbour of $x_i$ in $J$, for $1\le i<L$. A given walk has probability
\begin{equation}\label{eq:walk}
\frac1m\prod_{i=1}^{L-1}\frac1{\deg(x_i)} .
\end{equation}
Summing over all vertices except those of one position shows that the edge in each position is uniformly distributed over the edges of $J$. Since \eqref{eq:walk} reads the same in both directions, the walk can also be generated backwards, from a uniform last edge by uniformly random steps.

Generate it backwards. With probability at least $1/M$ the last edge lies in $F$, and then it is marked at position $L$. If the edge at position $s+1$ is marked, then by the definition of the marks, with probability at least $\alpha$ the edge chosen at position $s$ is marked and step $s-1$ has the prescribed sign and agreement bit. There are $L-1\le4$ steps. So with probability at least
\[
c=\alpha^4/M>0
\]
all signs and agreement bits are those of $w$ and $uv$.

\emph{Step 4: the other pairs cross.} It remains to exclude walks in which two curves $x_i,x_j$ with $j\ge i+2$ coincide or touch. Here a touching of any type counts, including one at a free endpoint. By \cite[Theorem~4]{ak26}, which allows curves to touch at endpoints, there is a constant $C$ such that every $r$ curves of the family have at most $Cr^{3/2}$ touching pairs.

Let $U$ and $V$ be two sets of at least $D$ curves, and choose $x\in U$ and $y\in V$ independently and uniformly. We may do this by first choosing independent uniform $D$-element subsets $U'\subseteq U$ and $V'\subseteq V$, and then $x\in U'$ and $y\in V'$. Given $U'$ and $V'$, at most $D$ of the $D^2$ choices $(x,y)$ have $x=y$. The union $U'\cup V'$ has at most $2D$ curves, so at most $2C(2D)^{3/2}$ choices give a touching pair. Hence $x$ and $y$ coincide or touch with probability at most
\[
\eta(D)=\frac1D+\frac{2C(2D)^{3/2}}{D^2}\ \longrightarrow\ 0\qquad(D\to\infty).
\]

Return to the random walk of Step 3, without conditioning on its signs or agreement bits. By \eqref{eq:walk}, given the vertices $x_{i+1},\dots,x_{j-1}$ strictly between them, each pair consisting of a neighbour of $x_{i+1}$ and a neighbour of $x_{j-1}$ is equally likely to be $(x_i,x_j)$, also when $j=i+2$. So $x_i$ and $x_j$ are independent and uniform over these two neighbourhoods. The neighbourhoods have at least $D$ elements, so $x_i$ and $x_j$ coincide or touch with probability at most $\eta(D)$. A walk has at most six vertices and so at most $\binom62-5=10$ pairs that are not consecutive.

Choose $D\ge2M$ with $10\,\eta(D)<c$. Then with probability at least $c-10\,\eta(D)>0$ the walk has the prescribed signs and agreement bits, all its vertices are distinct, and all pairs that are not consecutive cross. This contradicts Lemma~\ref{lem:forbidden}.
\end{proof}

\subsection{Halving the ground}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Split the curves in the ground order into a first and a second half, as equal as possible, and repeat within each half until all blocks are single curves. This takes at most $\lceil\log_2n\rceil$ rounds. Every pair of curves is separated in exactly one round. By Lemma~\ref{lem:degenerate}, applied to the four touching types, a block that is split into $A$ and $B$ contributes at most $4D(|A|+|B|)$ touching pairs between $A$ and $B$ that are not at a free endpoint. The blocks of one round are disjoint, so each round contributes at most $4Dn$. With the touchings at free endpoints,
\[
T\le n+4Dn\lceil\log_2n\rceil\le(1+8D)\,n\log_2n\qquad(n\ge2).\qedhere
\]
\end{proof}

Where is the ground used? It gives all curves a common starting point, so that the two halves occupy two intervals of the order around $O$ and the search in Lemma~\ref{lem:forbidden} is finite and small. For curves in general position in the plane there is no such order, and we do not know a substitute.

\section{Questions}\label{sec:questions}

For grounded families the maximum of $T$ is of order $n\log n$ (Corollary~\ref{cor:theta}). For arbitrary families there remains a gap between $\tfrac14 n\log_2 n$ and $O(n^{3/2})$.

\begin{question}
What is the maximum number of touching pairs in a precisely $1$-intersecting family of $n$ curves? Is it $\Theta(n\log n)$?
\end{question}

\begin{question}
Let $g(n)$ be the maximum number of touching pairs in a grounded precisely $1$-intersecting family of $n$ curves. Is $\limsup_{n\to\infty} g(n)/(n\log_2n)=\tfrac12$?
\end{question}

In the families of Theorem~\ref{thm:main} the minimum degree of the touching graph is $\log_2 n$. A positive answer to the first question would follow from a bound of the form: every family of $n$ curves that is precisely $1$-intersecting has a curve touching $O(\log n)$ others. It would also be good to have a description of the meeting orders of Rule~3, or of some other family with touching graph $Q_d$, from which sphericity follows without computation.

\section{Code and data}\label{sec:code}

\begin{sloppypar}
Both closure programs of Proposition~\ref{prop:closure}, the direct construction and face count of $D_d$ for $d\le8$, the restriction checks, the check of Tables~\ref{tab:triples}--\ref{tab:d3} and of the examples against the programs, the two searches of Lemma~\ref{lem:forbidden}, and the controls are in the repository \url{https://github.com/jvvk/mathematics}, folder \texttt{touching-pairs-of-curves}, tag \texttt{touching-pairs-of-curves-v2}, archived on Zenodo as \doi{10.5281/zenodo.25671451} (version~1: \doi{10.5281/zenodo.25654054}). They use only the Python standard library and run in under a minute; a suite of $23$ planted errors in the checks, each rejected, is included. Version~2 adds Theorem~\ref{thm:upper} and Section~\ref{sec:upper}, which answer the second question of version~1; the other results are unchanged. Prepared with AI assistance.
\end{sloppypar}

\end{document}